\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1.1in]{geometry}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Sharp switching work for an exact finite-time local vacuum exchange},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Sharp switching work for an exact finite-time local vacuum
exchange}
  \author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\date{}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
A smooth compact rotation of two equal-mass Klein--Gordon fields in one
spatial dimension can replace the measured field on one interval by an
independent vacuum copy while leaving a separated interval untouched. We
show that for a prescribed pulse of duration \(d/8\) at separation
\(d\), the integral of the absolute mean switching power has order
\(d^{-1}\log(1/(md))\) at fixed positive mass and fixed interval
lengths. The same order bounds the transient total free quadratic energy
of both fields. The proof retains an exact factor of the pulse in the
derivative of the energy-weighted creation columns, yielding an
integrated estimate that does not use cancellation of positive and
negative mean power. We express the positive leading coefficient of the work through a classical zero-mass Cauchy problem, with a remainder of order \(d^{-1}\). Both results use the prescribed drive and canonical energy convention.
\end{abstract}

\section{Main result}\label{main-result}

Section 7 identifies the leading coefficient and the role of the two spatial transitions. The local product mechanism follows Fewster {[}1{]}; Sanders {[}2{]}
considers a different resource described by energy density in three spatial dimensions. A companion manuscript [6] studies the least outgoing energy over states with prescribed restrictions. We use the same two-copy rotation principle here. The input in this problem includes the entire time history of a specific control. A bound on
final energy alone does not bound the absolute switching work when the
mean power can change sign. We therefore keep both continuum fields in
the accounting and control the power throughout the pulse.

\textbf{Main theorem.} For the pulse defined in (2) at angle \(\pi/2\),
fixed positive interval lengths and fixed \(m>0\), there are constants
\(0<c<C<\infty\) such that, for all sufficiently small \(d\),

\[
 c\,\frac{\log(1/(md))}{d}
 \ \le\ W_{\rm abs}(d)
 :=\int_{\mathbb R}\big|g'(t)\langle K\rangle_t\big|\,dt
 \ \le\ C\,\frac{\log(1/(md))}{d}.
\tag{1}
\]

The upper bound uses the evolution of the energy-weighted creation block
at \textbf{every} time in the pulse. Its energy derivative contains the
pulse amplitude as an exact factor. After removing that factor on the
open switching interval, the remaining integral controls the time
derivative of the mean charge \(\langle K\rangle\). This controls the
absolute work even if the power changes sign. The final free energy
enters the proof of the lower bound only.

\section{The drive and the accounting
convention}\label{the-drive-and-the-accounting-convention}

Use \(\hbar=c=1\), the intervals \((-\ell_L,0)\) and \((d,d+\ell_R)\) on
\(t=0\), and the incoming product of two free mass-\(m\) vacua. Fix the
following dimensionless variables and profiles

\[
\begin{aligned}
 T&=d/8,\quad s=(t+2T)/T,\quad y=(x-d+4T)/T,\quad
 L=\ell_R/T,\quad \mu=mT,\\
 \rho(s)&= Z^{-1}e^{-1/[s(1-s)]}\mathbf 1_{(0,1)}(s),
 \qquad \int\rho=1,\quad F(y)=\int_{-\infty}^y\rho(u)\,du,\\
 f(s)&=(\pi/2)\rho(s),\qquad g(t)=T^{-1}f(s),\\
 \chi(y)&=F(y)F(L+8-y),\qquad \chi_d(x)=\chi(y).
\end{aligned}
\tag{2}
\]

Here \(\rho\) is defined to be zero off the open interval. The
laboratory connection has \(a_t=g(t)\chi_d(x)\), \(a_x=0\),
\(D_t=\partial_t-a_tJ\), with \(J_{12}=1\), \(J_{21}=-1\),
\(J_{11}=J_{22}=0\). Its curvature is \(-g\partial_x\chi_d\). No
time-dependent change of gauge or energy subtraction is made. The classical control norm squared is
\(\int (|\partial_t a_t|^2+|\partial_x a_t|^2+m^2|a_t|^2)\,dt\,dx\) for each \(d\). That budget is allowed to
depend on \(d\).

With \(q\) the real field doublet and \(p=D_tq\), the Hamiltonian is
\(H_0+gK\), with the fixed free-vacuum subtraction and

\[
 H_0=\frac12\int :(|p|^2+|\partial_xq|^2+m^2|q|^2):\,dx,\qquad K=\int :p^T\chi_d Jq:\,dx .
\]

Set \(Q=q\), \(P=Tp\), \(\nabla=\partial_s-f\chi J\),
\(D=-i\partial_y\), \(\Omega=\sqrt{D^2+\mu^2}\). The exact scaled
equations and work variables are

\[
\begin{aligned}
 &\nabla Q=P,\qquad \nabla P=-\Omega^2 Q,\qquad
 K=\int :P^T\chi JQ:\,dy,\\
 &\mathcal E(s)=T\langle H_0\rangle_t,\qquad
 \kappa(s)=\langle K\rangle_t,\qquad
 T W_{\rm abs}=\int_0^1|f'(s)\kappa(s)|\,ds .
\end{aligned}
\tag{3}
\]

The scaling is canonical in one spatial dimension. The scaled free
energy is the expectation of \(d\Gamma(\Omega)\) with both species
included. During the pulse the momentum used in it is \(P=\nabla Q\).
The full scaled Hamiltonian has the additional term \(fK\).

The support of \(\chi\) is \([0,L+8]\), and it is one on \([1,L+7]\).
Readout occurs at \(s=2\). During \(0\le s\le1\) the right backward
cones stay in \([2,L+6]\) and the left cones stay at \(y\le-2\). Thus
the left data are free, and both right data are freely propagated data
rotated by \(e^{(\pi/2)J}\). Finite propagation and Cauchy uniqueness
{[}3{]} justify this comparison independently in each cone. At the full
exchange angle the left Weyl factors of copy one use only incoming copy
one and the right factors use only incoming copy two. Their expectation
factorizes and each is the same free-vacuum marginal; by normality the
identity extends in each variable to the generated von Neumann algebras.
The uniform rotation is used only for the cone comparison, not as the
laboratory drive. The outgoing state is Hadamard: the normally
hyperbolic coupled system has the same principal cones and agrees with
the free system outside a compact time slab, with a real metric connection (the matrix \(J\) is skew). Both operators on the complexified doublet are real, formally hermitian and Green hyperbolic. Their common Minkowski principal symbol gives the same future and past null decomposition by [5, Theorem 5.3]. Thus [5, Theorem 5.22] applies to the incoming product vacuum.

We use the following fixed-\(d\) identity with continuous \(\kappa\),
justified in the Appendix including cutoff removal,

\[
 \mathcal E(s)+f(s)\kappa(s)=\int_0^s f'(u)\kappa(u)\,du,\qquad
 \mathcal E(0)=\kappa(0)=0.
\tag{4}
\]

\section{The energy-weighted columns of the original creation
block}\label{the-energy-weighted-columns-of-the-original-creation-block}

For \(k\in\mathbb R\) let \(\omega=\omega_k=\sqrt{k^2+\mu^2}\). Solve
(3) on the two input columns with unnormalized data

\[
 Q_k(0,y)=e^{iky}I_2,\qquad P_k(0,y)=i\omega e^{iky}I_2 .
\]

These have the \textbf{negative} time-frequency sign \(e^{+i\omega s}\).
Define the matrix-valued functions

\[
 R_k=\Omega Q_k+iP_k,\qquad B_k=[\Omega,\chi]JQ_k .
\tag{5}
\]

Throughout, the \(L^2(dy)\) norms and inner products include the
Frobenius sum over input and output species. For each finite \(L\) and
\(\mu>0\) the solution differs from the free plane wave by smooth
spatially compact data at each finite time. The free plane wave cancels
in \(R_k\). In particular the operations in (5) can be performed on the
plane wave and its compact correction separately.

Use the unitary Fourier transform \(e^{-iky}/\sqrt{2\pi}\) on both
doubled coordinates. For \(z=(\Omega^{1/2}Q+i\Omega^{-1/2}P)/\sqrt 2\),
the input \((z,\bar z)=(0,e^{iky}I_2/\sqrt{2\pi})\) in the complexified
system gives the above \(Q_k,P_k\) divided by \(\sqrt{4\pi\omega}\).
Consequently, up to free unitary phases, the column of
\(\Omega^{1/2}\beta_s\) is \(R_k/\sqrt{8\pi\omega}\). Equivalently,

\[
 \mathcal E(s)=\|\Omega^{1/2}\beta_s\|_{\rm HS}^2
 =\frac{1}{8\pi}\int_{\mathbb R}\frac{\|R_k(s)\|_2^2}{\omega_k}\,dk .
\tag{6}
\]

One can first superpose smooth compact momentum packets to identify the
kernel and then use the square-integrability proved below. This
normalization counts the total Minkowski energy of both fields with the
vacuum value subtracted. In particular there is no second inverse
frequency on the output leg.

Differentiating (5) gives the exact equation

\[
 \partial_s R_k=(-i\Omega+f\chi J)R_k+f B_k,\qquad
 \partial_s\|R_k\|_2^2=2 f\,\operatorname{Re}\langle R_k,B_k\rangle .
\tag{7}
\]

The homogeneous generator is skew-adjoint. This identity will retain the
factor \(f\) all the way to (4).

\section{Uniform estimates at all stop
times}\label{uniform-estimates-at-all-stop-times}

For \(0<\mu\le1\), \(L>0\), \(0\le s\le1\) we prove

\[
 \|R_k\|_2\le C h(k),\qquad \|B_k\|_2\le C,\qquad
 h(k)=\begin{cases}1,& |k|\le1,\\ |k|^{-1},& |k|>1.\end{cases}
\tag{8}
\]

The constants below depend only on the fixed profile and upper bounds on
its indicated derivatives. In particular they do not involve the growing
length of the plateau, \(\|\chi\|_2\), or an inverse power of \(\mu\).

\textbf{Forced energy estimate.} Write
\(\mathcal P_\mu=\nabla^2-\partial_y^2+\mu^2\). For
\(\mathcal P_\mu w=H\) with zero data, use

\[
 Z_w^2=\|\nabla w\|_2^2+\|\partial_y w\|_2^2+(1+\mu^2)\|w\|_2^2 .
\]

The derivative of \(Z_w^2/2\) is the real part of

\[
 \langle \nabla w,H\rangle+
 \langle w,\nabla w\rangle+
 \langle\partial_y w,f\chi'Jw\rangle .
\]

This follows by integration by parts and skewness of \(J\). Hence on the
unit time interval

\[
 \sup_s Z_w(s)\le \exp(1+\|f\|_1\|\chi'\|_\infty)
                   \int_0^1\|H(u)\|_2\,du .
\tag{9}
\]

The extra \(\|w\|_2^2\) makes the estimate uniform down to zero mass.

\textbf{Transport and residual.} Put \(\psi=e^{i(ky+\omega s)}\),
\(v=k/\omega\), \(\mathcal L_v=\nabla-v\partial_y\) and
\(\mathcal P_0=\nabla^2-\partial_y^2\). Exactly,

\[
 \mathcal P_\mu(\psi U)=\psi(2i\omega\mathcal L_v U+\mathcal P_0 U).
\]

Use two transport solutions

\[
 \mathcal L_v U_0=0,\quad U_0(0)=I_2,\qquad
 \mathcal L_v U_1=-\mathcal P_0 U_0,\quad U_1(0)=0 .
\tag{10}
\]

In fact \(U_0=\exp[J\int_0^s f(u)\chi(y+v(s-u))\,du]\) and

\[
 \mathcal P_0 U_0=(v^2-1)\partial_y^2 U_0+v f\chi' J U_0 .
\]

All spatial derivatives of positive order of \(U_0\), its covariant time
derivative, and \(\mathcal P_0 U_0\) are supported within distance \(s\)
of the two ramps \([0,1]\) and \([L+7,L+8]\). The same holds for \(U_1\)
and its derivatives. In fact, writing \(y_u=y+v(s-u)\), one has

\[
 U_1(s,y)=-\int_0^s
 U_0(s,y)U_0(u,y_u)^T\,(\mathcal P_0 U_0)(u,y_u)\,du .
\]

The total length of these neighborhoods is at most six. Differentiating
the explicit rotation and the characteristic integral for \(U_1\) bounds
each fixed derivative in supremum norm uniformly for \(|v|\le1\). In
particular \(\mathcal P_0 U_j\) and their first spatial derivatives have
uniformly bounded \(L^2\) norms. Time derivatives of \(U_0\) alone need
not be localized, which is why the covariant derivative occurs here.

Choose \(U=U_0\) for \(|k|\le1\) and \(U=U_0+U_1/(2i\omega)\) for
\(|k|>1\). The trial wave \(\psi U\) has the exact initial data, since
\(\mathcal P_0 U_0(0)=0\). Its residual is \(\psi\mathcal P_0 U_0\) in
the first case and \(\psi\mathcal P_0 U_1/(2i\omega)\) in the second.
Applying (9) to \(w=Q_k-\psi U\) proves

\[
 \sup_s Z_w(s)\le C h(k).
\tag{11}
\]

The transport approximation is used only through this bound on the exact
remainder.

\textbf{Cancellation in the energy column.} Let
\(\delta_k(\xi)=\omega_{k+\xi}-\omega_k\). Then

\[
 |\delta_k(\xi)|\le|\xi|,\qquad
 0\le\delta_k(\xi)-v\xi
   =\frac{\xi^2-\delta_k(\xi)^2}{2\omega}\le\frac{\xi^2}{2\omega}.
\tag{12}
\]

For the trial wave, the two terms in \(R_k\) combine to give

\[
 \psi^{-1}R_k^{\rm trial}
   = \delta_k(D)U+i\nabla U
   = [\delta_k(D)-vD]U+i\mathcal L_v U .
\]

At low frequency use the first expression, bounded in norm by
\(\|\partial_y U_0\|_2+\|\nabla U_0\|_2\). At high frequency the second
expression is bounded by
\((\|\partial_y^2 U\|_2+\|\mathcal P_0 U_0\|_2)/(2\omega)\). These
multiplier estimates annihilate the constant background of \(U\). The
error costs at most \(\|\Omega w\|_2+\|\nabla w\|_2\). This proves the
first part of (8).

For the commutator term of the trial wave the constant symbol \(\omega\)
cancels, so

\[
 \|[\Omega,\chi]J(\psi U)\|_2
 \le \|\partial_y(\chi U)\|_2+\|\chi\|_\infty\|\partial_y U\|_2\le C .
\]

On the remainder use
\(\|\Omega(\chi w)\|_2+\|\chi\Omega w\|_2\le C Z_w\). This proves (8).
Only derivatives and the localized residual are needed from the plateau
profile.

\textbf{One checkable constant for (8).} Define

\[
 \begin{aligned}
  M_{\rm tr}=\max_{|v|\le1,\,0\le s\le1}
  \sum_{j=0}^1\big(&\|\partial_y U_j\|_2+\|\partial_y^2 U_j\|_2\\
             &+\|\mathcal P_0 U_j\|_2+\|\chi' U_j\|_2\big)
  \quad\text{at }L=1 .
 \end{aligned}
\]

Every term is unchanged for any \(L>0\) because the two enlarged ramps
are disjoint and each characteristic sees at most one ramp. The right
contribution is simply translated. Thus \(M_{\rm tr}\) uses only compact
integrations and a compact maximum over the fixed profiles. Put
\(\gamma=\exp(1+\|f\|_1\|\rho\|_\infty)\). Equation (11) holds with
\(\gamma M_{\rm tr}\), and both constants in (8) may be taken to be

\[
 C_{\rm tr}=\big[2+(2+\|\rho\|_\infty)\gamma\big]M_{\rm tr}.
\]

Indeed the trial bounds cost at most \(2M_{\rm tr}\) with the respective
weights in (8). The remainder bounds follow from
\(\|\Omega w\|_2\le Z_w\) and
\(\|\Omega(\chi w)\|_2\le\|\Omega w\|_2+\|\chi'\|_\infty\|w\|_2\).

\textbf{Output-frequency tail.} For clarity one also has
\(\sup_{s,k}\|\Omega R_k\|_2\le C\) uniformly in \(\mu,L\). Indeed
\(\partial_y R_k^{\rm trial}\) is bounded by differentiating the
preceding multiplier expressions. The derivative of \(\psi\) costs
\(|k|h(k)\) and the differentiated amplitudes use at most three spatial
derivatives of \(U\) and one of \(\mathcal P_0 U_0\). For
\(H=\mathcal P_\mu w\) in (11), \(\|\partial_y H\|_2\le C\) by the same
\(|k|h(k)\) bound. The differentiated equation is

\[
 \mathcal P_\mu\partial_y w
 =\partial_y H+ f'\chi'J w+2f\chi'J\nabla w .
\]

Its data vanish, so (9) bounds \(Z_{\partial_y w}\). Use
\(\partial_y\nabla w=\nabla\partial_y w-f\chi'Jw\) to finish. This also
justifies (7) in the spatial Hilbert space.

\section{From all-time bounds to absolute switching
work}\label{from-all-time-bounds-to-absolute-switching-work}

The two integrals controlling (6) and the derivative in (7) converge
uniformly in the stop time for each \(\mu>0\). In particular,

\[
 \int_{\mathbb R}\frac{h(k)^2}{\omega_k}\,dk
 \le\int_{\mathbb R}\frac{h(k)}{\omega_k}\,dk
 \le 2\operatorname{arsinh}(1/\mu)+2 .
\tag{13}
\]

The low-input band contributes one logarithm. The high-input band for
the derivative is bounded by \(2\int_1^\infty k^{-2}\,dk\). Set

\[
 \mathcal J(s)=\frac{1}{4\pi}
   \int_{\mathbb R}\frac{\operatorname{Re}\langle R_k(s),B_k(s)\rangle}{\omega_k}\,dk .
\]

Integration of (7), or dominated differentiation, gives

\[
 \mathcal E'= f\mathcal J,\qquad
 \sup_{0\le s\le1}\big(\mathcal E(s)+|\mathcal J(s)|\big)
      \le C[1+\log(1/\mu)] .
\tag{14}
\]

For example, if the two bounds in (8) use constants \(C_R,C_B\), one may
take
\(|\mathcal J|\le C_R C_B [2\operatorname{arsinh}(1/\mu)+2]/(4\pi)\). No
positive lower bound on \(f\) has been used.

For the exact solution, restriction of both integrals to \(|k|\le N\)
and outgoing \(\Omega\le N\) makes an error at most
\(C[1+\log(N/\mu)]/N\) for \(N\ge2\), uniformly in \(s\). Indeed use (8)
outside the incoming band. Inside it,
\(\|\mathbf 1_{\{\Omega>N\}}R_k\|_2\le C/N\) by the output-tail
estimate, and the other factor is bounded. This error divided by
\(1+\log(1/\mu)\) tends to zero uniformly for \(0<\mu\le1\). The
separate approximation of the \textbf{dynamics} in the Appendix is
needed to verify the work convention.

\textbf{Recovering the mean charge.} Differentiate (4) distributionally
on \((0,1)\) and insert (14). One obtains

\[
 f(\kappa'+\mathcal J)=0 .
\]

The prescribed bump is strictly positive on the open interval. On each
compact subinterval division by \(f\) is valid. Continuity of \(\kappa\)
to both endpoints, \(\kappa(0)=0\) and boundedness of \(\mathcal J\)
therefore give

\[
 \kappa(s)=-\int_0^s \mathcal J(u)\,du,\qquad 0\le s\le1.
\tag{15}
\]

In particular there is no endpoint estimate involving \(1/\min f\) or
\(\int |f'|/f\). The constant of integration is fixed by the incoming
vacuum and by the normal ordering of \(K\). Stopping at \(s\) means
evaluating the actual evolution there, with no additional physical
switch.

Taking the absolute value of the mean power \textbf{before} the time
integration now yields

\[
 \boxed{\displaystyle
 W_{\rm abs}\le
 \frac{\|f'\|_1}{T}\,\sup_{0\le s\le1}|\mathcal J(s)|
 \le \frac{\|f'\|_1 C_{\rm tr}^2}{2\pi T}\big[\operatorname{arsinh}(1/\mu)+1\big].}
\tag{16}
\]

The instantaneous power is zero outside the active interval. The free
energy is zero before it and constant after it. Bound (16) holds also
for the absolute work accumulated up to any laboratory stop time,
including both endpoints. The full signed integral is
\(\mathcal E(1)/T\) by (4). An upper bound on that signed integral alone
would not prove (16).

\section{Matching lower bound for the same
pulse}\label{matching-lower-bound-for-the-same-pulse}

This lower check concerns the same absolute work. A nonzero
low-frequency contribution survives the full-angle exchange. The
argument must allow the two ramps to recede from each other in scaled
coordinates.

Write \(U_k^{\rm ex}=\psi^{-1}Q_k\), \(V_k=\nabla U_k^{\rm ex}\). Let
\(U_*\) be the real solution of \(\mathcal P_0 U_*=0\) with constant
initial data \(I_2\) and zero covariant velocity, and
\(V_*=\nabla U_*\). This is an auxiliary classical solution for each
\(L\). It invokes no massless vacuum. For \(|k|\le1\), (10)--(11) give
uniform \(L^2\) bounds on \(\partial_y U_k^{\rm ex}\) and \(V_k\) by
differentiating \(\psi^{-1}w\) and using \(\omega\le\sqrt2\). Moreover

\[
 \mathcal P_0(U_k^{\rm ex}-U_*)=-2i\omega V_k+2ik\,\partial_y U_k^{\rm ex}.
\]

The difference has zero initial data. Applying (9) at mass zero proves

\[
 \|\partial_y(U_k^{\rm ex}-U_*)\|_2+\|V_k-V_*\|_2\le C\omega .
\tag{17}
\]

By finite propagation \(\partial_y U_*\) is supported in the same two
enlarged ramps, so its \(L^1\) norm is uniformly bounded by its \(L^2\)
bound times \(\sqrt6\).

For \(\xi\ne0\) put \(b_k(\xi)=\delta_k(\xi)/\xi\). It satisfies

\[
 |b_k|\le1,\qquad
 |b_k(\xi)-\operatorname{sgn}\xi|\le \min(2,2\omega/|\xi|).
\]

The second bound follows from
\(\big|\omega_{k+\xi}-|\xi|\big|\le\omega\) by the Euclidean triangle
inequality. The right side has \(L^2(d\xi)\) norm \(O(\sqrt\omega)\).
The Fourier transform of \(D U_*\) is uniformly bounded by the preceding
\(L^1\) estimate, regardless of the ramp separation. Since

\[
 \psi^{-1}R_k=b_k(D)D U_k^{\rm ex}+i V_k ,
\]

Plancherel and (17) give the following uniform comparison for
\(\omega\le1\),

\[
 \big\|\psi^{-1}R_k-\big(\operatorname{sgn}(D)D U_*+iV_*\big)\big\|_2
 \le C\sqrt{\omega}.
\tag{18}
\]

The multiplier \(\operatorname{sgn}(D)D\) has real even symbol
\(|\xi|\). On the real input its output is real, and its squared norm is
\(\|\partial_y U_*\|_2^2\). Thus the two limiting terms in (18) cannot
cancel in the squared norm. At \(s=1\), the cones at \(y=-1\) and
\(y=2\) give \(U_*(1,-1)=I_2\) and \(U_*(1,2)=e^{(\pi/2)J}\).
Cauchy--Schwarz on this interval gives

\[
 \|\partial_y U_*(1)\|_2^2\ge
 \frac{\|e^{(\pi/2)J}-I_2\|_{\rm F}^2}{3}=\frac43 .
\]

It follows that \(\|R_k(1)\|_2\ge c_0>0\) for \(\omega\le\omega_0\) with
fixed \(\omega_0>0\), uniformly in \(L\). For \(\mu\le\omega_0/2\)
integrate (6) on \(|k|\le\omega_0/2\). This yields
\(\mathcal E(1)\ge c_1\operatorname{arsinh}(\omega_0/(2\mu))\). Now the
signed work gives the allowed \textbf{lower} comparison
\(W_{\rm abs}\ge\mathcal E(1)/T\). Together with (16), \(T=d/8\) and
\(\mu=md/8\), this proves (1).

\section{The leading coefficient of absolute work}
Let
\[
 a(s)=\int_{\mathbb R}\chi'(y)
 \operatorname{tr}\big((\partial_y U_*)^T J U_*\big)(s,y)\,dy,\qquad
 A_0(s)=\int_0^s a(u)\,du .
\]
These functions can be computed at \(L=1\). Each point of either ramp
has a backward cone meeting only that transition, with constant data
at its base. Translating the right ramp therefore leaves its integral
unchanged. We claim that
\[
 W_{\rm abs}(d)=\frac{C_*}{d}\log\frac1{md}+O(d^{-1}),\qquad
 C_*=\frac4\pi\int_0^1 |f'(s) A_0(s)|\,ds>0 .
\]

To see why the nonlocal multiplier in (7) leads to a local coefficient,
write \(U_e=U_k^{\rm ex}\). For \(\omega\le1\),
\[
 \psi^{-1} B_k=\delta_k(D)(\chi J U_e)-\chi J\delta_k(D) U_e
 = [|D|,\chi]J U_*+O_{L^2}(\sqrt{\omega}).
\]
Indeed (9) applied as in (17) controls also the undifferentiated
difference in \(L^2\) by \(C\omega\), so replacing \(U_e\) by \(U_*\)
costs \(O(\omega)\) by (12) and the product rule. Both \(D U_*\) and
\(D(\chi J U_*)\) have uniformly bounded \(L^1\) norms by localization
and the bounded values of the classical solution on the two ramps
(fixed smooth cone data up to translation). The multiplier argument of
(18) thus applies to both terms.

Taking the real pairing with (18) removes \(iV_*\), since the limiting
commutator is real. Skewness eliminates the pairing of \(|D|U_*\)
with \(\chi J|D|U_*\). By Plancherel the remaining pairing is
\(\langle\partial_y U_*,\partial_y(\chi J U_*)\rangle=a(s)\),
again by skewness. One may subtract \(I_2\) from the first argument
before applying \(|D|\). Thus uniformly in time,
\[
 \mathcal J(s)=\frac{a(s)}{2\pi}\log(1/\mu)+O(1).
\]
In fact on \(|k|\le1/2\), for \(\mu\le1/2\), the integrated error
is bounded by a constant times \(\int_{-1/2}^{1/2}|k|^{-1/2}dk\).
The main integral in this band is \(2\operatorname{arsinh}(1/(2\mu))\)
before the factor \(1/(4\pi)\), and (8) controls the complement.
Now (15), the reverse triangle inequality inside (3), and \(T=d/8\)
give the expansion. Section 6 forces strict positivity. As a check,
the classical equation gives
\[
 \tfrac12\partial_s(\|\partial_y U_*\|_2^2+\|V_*\|_2^2)=f a .
\]
Consequently \(\int |f'A_0|\ge |\int f'A_0|=\int f a\ge 2/3\)
by the same endpoint estimate.

\appendix

\section{Verification of the fixed-gap balance at every
stop}\label{verification-of-the-fixed-gap-balance-at-every-stop}

This step fixes the meaning of \(\kappa\) and rules out a missing
boundary or subtraction term in (15). Hold \(\mu>0\) and \(L<\infty\)
fixed here. Constants in this Appendix are \textbf{not} small-gap
estimates.

In the \(z,\bar z\) representation the perturbation in the first row is
\(f(Az+B\bar z)\) with

\[
 A=\tfrac12(X+Y)J,\quad B=\tfrac12(X-Y)J,\qquad
 X=\Omega^{1/2}\chi\Omega^{-1/2},\quad Y=\Omega^{-1/2}\chi\Omega^{1/2}.
\]

Here \(A^*=-A\), \(B^T=B\) in the real position convention. The operator
\(B\) differs from the mode function \(B_k\) of (5). Its Fourier kernel
has scalar factor
\((\omega_p-\omega_k)\widehat\chi(p-k)/(2\sqrt{2\pi\omega_p\omega_k})\)
multiplying \(J\). Hence

\[
 \|B\|_{\rm HS}^2\le\|\chi'\|_2^2/(4\mu),
 \qquad \|A-\chi J\|_{\rm HS}\le\|\chi'\|_2/(2\sqrt\mu).
\]

Indeed \(|\omega_p-\omega_k|\le|p-k|\),
\(\int dk/(\omega_{k+r}\omega_k)\le\pi/\mu\) and the numerator for
\(A-\chi J\) uses \((\sqrt{\omega_p}-\sqrt{\omega_k})^2\). This gives
bounded one-particle generators in the interaction picture and a
Hilbert--Schmidt creation block, hence Fock implementability {[}4{]}.

Let \(\Pi_\Lambda=\mathbf1_{\{\Omega\le\Lambda\}}\) and compress \(A,B\)
on both sides by \(\Pi_\Lambda\), leaving free propagation intact. This
is an auxiliary approximation, never the physical control. In
Schrödinger-picture phases let \(n=\beta\beta^*\), \(r=\alpha\beta^T\)
be the normal and pair densities for the incoming vacuum. The
Wick-ordered charge has expectation

\[
 \kappa=\operatorname{Tr}(iA n)+
             \operatorname{Re}\operatorname{Tr}((iB)^* r).
\tag{19}
\]

Indeed the number and symmetric pair coefficients of \(K\) are \(iA,iB\)
respectively, as follows from \(\partial_s z=-i\Omega z+f(Az+B\bar z)\)
with the standard one-half in front of pair creation plus its adjoint.
Equation (19) has zero vacuum constant. The same formula with all
quantities compressed or evolved by the compressed coefficients defines
\(\kappa_\Lambda\).

On the active frequency subspace let \(H_1=\Omega+fiA_\Lambda\) and
\(\Delta=fiB_\Lambda\). The cutoff covariances obey

\[
 \begin{aligned}
 i n'&=[H_1,n]+\Delta r^*-r\Delta^*,\\
 i r'&=H_1r+rH_1^T+\Delta n^T+(1+n)\Delta .
 \end{aligned}
\]

These follow by differentiating the two Bogoliubov blocks. In the
derivative of
\(\operatorname{Tr}(H_1 n)+\operatorname{Re}\operatorname{Tr}(\Delta^* r)\)
the covariance derivatives contribute
\(-2\operatorname{Im}\operatorname{Tr}(\Delta^*H_1r)\) and its opposite.
The remaining derivative is \(f'\kappa_\Lambda\). The traces are
justified by bounded frequency, trace-class \(n\) and Hilbert--Schmidt
\(r,\Delta\). This proves the cutoff version of (4).

\textbf{Convergence of the work.} In the interaction picture write \(G\)
for the doubled perturbation with first row \((A,B)\) and second row
\((\bar B,\bar A)\), and
\(\mathcal D=\operatorname{diag}(\Omega,-\Omega)\). The generator is
\(f(s)e^{is\mathcal D}Ge^{-is\mathcal D}\). Take
\(M_0\ge 1+\|A\|_{\rm op}+\|B\|_{\rm HS}\), \(b_0=\|B\|_{\rm HS}\) and
\(q_0=\|f\|_1\). The same bounds apply to all projections. For an
arbitrary time segment with integrated absolute amplitude \(q\), ordered
integration bounds the propagator by \(e^{M_0 q}\) and its creation
block in Hilbert--Schmidt norm by \(b_0 q e^{M_0 q}\). For the latter,
telescope a product of \(j\) doubled factors against its diagonal
product, estimating the upper-right block by \(j b_0 M_0^{j-1}\) by
taking the first off-diagonal factor from the left.

As \(\Lambda\to\infty\), \(A_\Lambda\) converges strongly with its
adjoint and \(B_\Lambda\) in Hilbert--Schmidt norm. The Dyson series
therefore gives strong convergence with adjoints for \(\alpha_\Lambda\)
and Hilbert--Schmidt convergence for \(\beta_\Lambda\), uniformly in the
stop time. For each term, use finite-rank approximation next to a
Hilbert--Schmidt factor and bound the integral of the difference over
the full time simplex. The preceding summable bounds apply. Free phases
preserve these conclusions by strong continuity on compact time
intervals. Thus \(n_\Lambda\to n\) in trace norm and \(r_\Lambda\to r\)
in Hilbert--Schmidt norm uniformly. In taking products one uses uniform
strong convergence on compact sets of vectors, or finite-rank
approximation of the continuous Hilbert--Schmidt paths. Formula (19)
yields continuous \(\kappa\) and uniform convergence
\(\kappa_\Lambda\to\kappa\). In particular both the signed and absolute
mean power integrals converge, since their differences in absolute value
are bounded by \(\|f'\|_1\sup_s|\kappa_\Lambda-\kappa|\).

\textbf{Convergence of the energy.} To see that energy cannot escape to
arbitrarily high frequencies in this approximation, use the stopped
coefficient \(v=f\mathbf1_{(-\infty,s]}\) in the interaction picture.
Its total variation is at most \(\|f'\|_1\), including the endpoint
jump. For \(v_\tau(u)=v(u-\tau)\), translation of the ordered integrals
multiplies the creation kernel by \(e^{i\tau(\omega_p+\omega_k)}\), also
for compressed generators. Duhamel's difference formula and the segment
bounds give

\[
 \|\beta_\Lambda[v_\tau]-\beta_\Lambda[v]\|_{\rm HS}
 \le b_0 e^{2M_0q_0}(1+2M_0q_0)\,\|v_\tau-v\|_1 .
\]

In the product of a later propagator, one perturbation and an earlier
propagator, the upper-right block uses either the later off-diagonal
block, the inserted off-diagonal block, or the earlier off-diagonal
block. These give the three terms of the bound. As
\(\|v_\tau-v\|_1\le|\tau|\|f'\|_1\), Fatou on the squared difference
quotient bounds
\(\|(\omega_p+\omega_k)\beta_\Lambda(p,k)\|_{L^2_{p,k}}\) uniformly in
\(\Lambda,s\) at this fixed gap. The energy above outgoing frequency
\(N\) is at most the square of that bound divided by \(N\). On bounded
frequencies use trace-norm convergence. This gives uniform convergence
of the energies to (6) and proves (4) for every \(s\).

The auxiliary projection is removed at each fixed gap. The estimates in
Sections 3--7 are made directly on the resulting unprojected local
equation with constants uniform in the gap. Thus the large fixed-gap
exponential in the Appendix does not enter (1), and no interchange of a
singular mass limit with the projected dynamics is required.

\section{Scope and references}\label{scope-and-references}

The localized rotation and product preparation are known from Fewster
{[}1{]}. Only the right-hand cone uses the auxiliary vacuum, and all
quadratic quantities are Wick ordered in the fixed incoming
representation. Sanders {[}2{]} gives a quasifree product criterion and,
in Theorem 3.2, a homogeneous construction with a renormalized
energy-density estimate in three spatial dimensions. These results serve
different purposes from the absolute mean work estimate above. The
second field remains in the energy accounting and can carry
correlations. The short-gap estimate is specific to this drive and
canonical gauge. It is not an infimum over alternative controls or
states with the specified marginals, not a work-fluctuation bound, and
not a calculation of the energy of a dynamical source. The control norm
is allowed to increase as the gap shrinks. The uniform transient
estimate is for the vacuum-subtracted free Hamiltonian in the fixed
canonical variables, not a time-dependent gauge invariant apparatus
energy.

\paragraph{Declarations.}
Funding and conflicts of interest are both absent.
No empirical data were used. All derivations are contained in the article.
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  C. J. Fewster, \href{https://arxiv.org/pdf/2508.21426v1}{Measurement
  and preparation protocols for quantum field theory on curved
  spacetimes}, Sections 2--4, especially equations (6), (8) and (9).
\item
  K. Sanders, \href{https://arxiv.org/pdf/2304.03120v2}{On separable
  states in relativistic quantum field theory}, Section 3, equation (24)
  and Theorem 3.2.
\item
  C. Bär, N. Ginoux and F. Pfäffle,
  \href{https://arxiv.org/pdf/0806.1036}{Wave Equations on Lorentzian
  Manifolds and Quantization}, Theorem 3.2.11, used for the causal
  Cauchy comparisons. Plane-wave data may be cut off outside each
  relevant backward cone.
\item
  J. Dereziński,
  \href{https://arxiv.org/pdf/math-ph/0511030}{Introduction to
  representations of the canonical commutation and anticommutation
  relations}, Section 6.4, Theorem 24, bosonic Shale criterion.
\item
  C. J. Fewster, \href{https://arxiv.org/abs/2503.12537v2}{Hadamard
  states for decomposable Green-hyperbolic operators}, Theorem 5.22.
\item L. Tao, Sharp energy cost of splitting two vacuum restrictions in the massive Klein--Gordon field, unpublished manuscript, 2026.
\end{enumerate}

\end{document}